\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,top=28mm,bottom=27mm,headheight=14pt,headsep=8mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,enumitem,fancyhdr,xcolor}
\definecolor{link}{RGB}{13,73,101}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark,needspace}
\hypersetup{pdftitle={Sharp Bounds and Rigidity for Rational Torsion on CM Abelian Varieties}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathbb A}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathfrak p}
\newcommand{\aaA}{\mathfrak a}
\newcommand{\Qb}{\overline{\Q}}
\newcommand{\Kb}{\overline K}
\newcommand{\eps}{\varepsilon}
\newcommand{\tors}{\mathrm{tors}}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\Nm}{\mathrm N}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\art}{art}
\DeclareMathOperator{\GL}{GL}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em,itemsep=2pt}
\renewcommand{\baselinestretch}{1.018}
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{19}{23}\selectfont\bfseries Sharp Bounds and Rigidity for Rational Torsion\\[2pt] on CM Abelian Varieties\par}
\end{center}
\begin{abstract}
For fixed $g\ge1$, let $T_g(d)$ be the maximum of $\#A(K)_{\mathrm{tors}}$ over $g$-dimensional CM abelian varieties over number fields of degree $d$. Put $X_d=d\log\log d$ and $C=e^\gamma\pi/\sqrt{3}$. We prove that $\limsup_{d\to\infty} T_g(d)/X_d^g=C^g$. For a fixed geometric isomorphism class the upper limit is zero unless the variety is isogenous to an elliptic power. In that case it equals $(e^\gamma\pi/\sqrt{|\mathrm{disc}(F)|})^g/[\mathcal O_F\Lambda:\Lambda]$, where $F$ is the imaginary quadratic CM field and $\Lambda$ is the period lattice. For $g\ge2$ and fixed $c>0$, the inequality $\#A(K)_{\mathrm{tors}}\ge cX_d^g$ forces $A$ to be $K$-isogenous to a CM elliptic power once $d$ is sufficiently large. Only finitely many geometric isomorphism classes occur. Excluding all $K$-isomorphic copies of elliptic powers reduces the upper limit to $C^g/2$.
\end{abstract}
\noindent{\small\textit{2020 Mathematics Subject Classification.} Primary 11G15. Secondary 11G10, 14K22.\par}
\noindent{\small\textit{Keywords.} Complex multiplication, abelian varieties, rational torsion, isogenies, period lattices.\par}

\section{Introduction}\label{sec:intro}
If a CM elliptic curve $E/K$ has $m$ rational torsion points, its $g$th power has $m^g$. Can any other construction improve on this one as the degree of $K$ grows? How much torsion can remain if we exclude actual powers, or if we exclude them up to isogeny? The answers depend on the distinction between isomorphism and isogeny over $K$.

Throughout, $K\subset\Qb\subset\C$ is a number field, $d=[K:\Q]$, and $g$ is fixed. We say that $A/K$ has CM if $\End^0_{\Kb}(A)=\End_{\Kb}(A)\otimes\Q$ contains an \'etale $\Q$-algebra of dimension $2g$, where $g=\dim A$. We impose no restriction on polarizations or endomorphism orders. Write $\sim_K$ for isogeny and $\cong_K$ for isomorphism of abelian varieties over $K$. Put
\[
 T_g(d)=\sup_{\substack{[K:\Q]=d,\ \dim A=g\\ A/K\ \mathrm{CM}}}
       \#A(K)_{\tors},\qquad X_d=d\log\log d\quad(d\ge3),\qquad C=\frac{e^\gamma\pi}{\sqrt3},
\]
where $\gamma$ is Euler's constant. All logarithms are natural. We take the degree to be exactly $d$ and an empty supremum of torsion orders to be zero. For $m=\exp A(K)_{\tors}$, Gaudron and R\'emond \cite[Theorem~1(2)]{GR} give $\varphi(m)\ll_g d$. Since $\#A(K)_{\tors}\le m^{2g}$, each nonempty supremum is a maximum.

\subsection{Three results}
For a geometric isomorphism class $X$ of CM abelian varieties of dimension $g$, let $T_X(d)$ restrict the supremum to $A_\C\cong X$. If $X$ is isogenous over $\C$ to a power of an elliptic curve with imaginary quadratic CM field $F$, choose a period lattice $\Lambda\subset F^g$ for $X$. It is commensurable with $\OO_F^g$. Set
\[
 s(X)=[\OO_F\Lambda:\Lambda],\qquad
 D_F=|\disc F|,\qquad C_F=e^\gamma\pi/\sqrt{D_F}.
\]
The index is intrinsic because a complex linear change of coordinates commutes with scalar multiplication by $\OO_F$. In dimension one it is the conductor of the CM order.

\begin{theorem}[Upper limits]\label{th:main}
For every $g\ge1$,
\[
 \limsup_{d\to\infty}\frac{T_g(d)}{X_d^g}=C^g,\qquad
 \limsup_{d\to\infty}\frac{T_X(d)}{X_d^g}=
 \begin{cases}
 C_F^g/s(X)&\text{if $X\sim_\C E^g$ with CM field $F$,}\\
 0&\text{otherwise.}
 \end{cases}
\]
\end{theorem}
The first formula extends Clark and Pollack \cite[Theorem~1.1]{CP}. The second extends their fixed-order calculation \cite[Theorem~1.4]{CP} and measures the effect of changing the integral lattice within one geometric isogeny class.

\begin{theorem}[Rigidity and sharp thresholds]\label{th:rigid}
Fix $g\ge2$ and $c>0$. For all sufficiently large $d$ in terms of $g,c$, if $A/K$ is a $g$-dimensional CM abelian variety and $\#A(K)_{\tors}\ge cX_d^g$, then
\begin{equation}\label{eq:exception}
 A\sim_K E^g\quad\text{for a CM elliptic curve $E/K$},\qquad
 \End_K(A)=\End_{\Kb}(A).
\end{equation}
Only finitely many geometric isomorphism classes $X=A_\C$ occur. In fact $C_F^g/s(X)\ge c$ for each of them, with $F=\End^0_{\Kb}(E)$.

Let $U_g(d)$ exclude all $A\cong_K E^g$ from the supremum defining $T_g(d)$, and let $V_g(d)$ exclude only such powers with $j(E)=0$. Then
\begin{equation}\label{eq:thresholds}
 \limsup_{d\to\infty}\frac{U_g(d)}{X_d^g}=\frac{C^g}{2},
 \qquad
 \limsup_{d\to\infty}\frac{V_g(d)}{X_d^g}
 =C^g\max\left\{\frac12,\left(\frac{\sqrt3}{2}\right)^g\right\}.
\end{equation}
\end{theorem}
In particular $c>C^g/2$ forces a $K$-isomorphism to a power. For every $0<c<C^g/2$ there are counterexamples in unbounded degree. The upper limits alone make no assertion at equality.

\begin{theorem}[Uniform power saving]\label{th:outside}
For each $g\ge2$ there exists $\kappa_g>0$ such that every $g$-dimensional CM abelian variety $A/K$ satisfies
\[
 \#A(K)_{\tors}\ll_g d^{g-\kappa_g}
\]
unless both conditions in \eqref{eq:exception} hold.
\end{theorem}
In particular this bound holds for all $A$ simple over $K$ of dimension $g\ge2$. Indeed, under \eqref{eq:exception} the image of one elliptic factor under a $K$-isogeny $E^g\to A$ is a nonzero proper abelian subvariety. The constants are uniform in the CM fields, endomorphism orders and polarizations. We do not obtain an effective degree threshold in Theorem~\ref{th:rigid}.

\subsection{The reduction to elliptic powers}
For an abelian subvariety $B\subset A$ defined over $K$ the kernel on torsion of the quotient map is $B(K)_{\tors}$. Consequently
\begin{equation}\label{eq:fil}
 \#A(K)_{\tors}\le\#B(K)_{\tors}\,\#(A/B)(K)_{\tors}.
\end{equation}
A $K$-isogeny $E^g\to A$ gives a filtration by the images of the successive partial products. Each successive quotient is $K$-isogenous to $E$ via the newly added factor, hence is a CM elliptic curve. Thus \eqref{eq:fil} bounds the order by $T_1(d)^g$ without assuming that isogenies preserve rational torsion. For $g\ge2$, combining Theorem~\ref{th:outside} with the construction $E^g$ gives, for a constant $B_g$,
\[
 T_1(d)^g\le T_g(d)\le
 \max\{T_1(d)^g,\,B_g d^{g-\kappa_g}\}.
\]
Thus $T_g(d)=T_1(d)^g$ eventually along every sequence on which $T_g(d)/X_d^g$ stays bounded away from zero. The global formula in Theorem~\ref{th:main} now follows from the case $g=1$ proved in \cite[Theorem~1.1]{CP}. For a fixed geometric class we choose a filtration whose conductors multiply to $s(X)$.

\subsection{Earlier work}
Silverberg \cite{Sil,SilCorr} studied uniform bounds in the CM case, with a correction concerning the passage beyond the absolutely simple case. We use the exponent bound of \cite{GR}. Gaudron and R\'emond \cite[pp.~2741--2742]{GR} compare the bound of order $X_d^{2g}$ deduced from the exponent with the order $X_d^g$ attained on elliptic powers. In \cite[Theorem~1.2 and pp.~708--709]{GR25} they give a general bound involving the Faltings height and discuss the necessary size of any uniform bound. Clark, Milosevic and Pollack \cite[\S1.2 and Theorem~1.6]{CMP} study the same extremal function from the viewpoint of typical boundedness. In dimension one, see Breuer \cite[Theorem~1.1]{Br} for a fixed curve, McNew, Pollack and Pomerance \cite[Remark~1.10]{MPP} for the lower constant, and Clark and Pollack \cite{CP1,CP} for uniform estimates.

For a fixed variety the problem takes a different form. Ratazzi \cite[Theorem~1.10 and Corollary~1.13]{Rat} studies the optimal exponent over finite extensions for square-free CM varieties. Hindry and Ratazzi \cite[Question~1.4 and Theorem~1.6]{HR} formulate a prediction in terms of Mumford--Tate groups and treat products of elliptic curves. See also \cite[Conjecture~1.1 and the preceding discussion]{HR12}. Le Fourn, Lombardo and Zywina \cite[Theorem~8.1]{LLZ} show that the exponent equals the dimension precisely for varieties geometrically isogenous to a power of a CM elliptic curve. Here the variety can vary with the field. The uniform estimate also distinguishes forms within a single geometric isogeny class.

Sections~\ref{sec:degree}--\ref{sec:simple} treat geometrically simple factors. Lombardo \cite[Theorems~1.1--1.3]{Lom} estimates degrees of full division fields. Our local argument must also handle partial torsion, including unequal valuations at conjugate primes. Section~\ref{sec:descent} treats descent. Section~\ref{sec:quant} estimates simultaneous norms for two elliptic curves with distinct CM fields. Section~\ref{sec:dichotomy} completes the power saving. Section~\ref{sec:rigidity} identifies and realizes the constants attached to individual lattices.

\Needspace{9\baselineskip}
\section{Two degree factors from complex multiplication}\label{sec:degree}
Write $G_M=\Gal(\Qb/M)$ for a number field $M\subset\Qb\subset\C$. We normalize $v_p$ on $\overline{\Q}_p$ by $v_p(p)=1$. For an ideal of a number field we use the integer valuation $v_{\PP}$ and the absolute norm $\Nm$. We set $v_{\PP}(0)=+\infty$. For a prime $p$ we write $T_p A$ for the Tate module and $V_p A=T_p A\otimes_{\Z_p}\Q_p$, with Galois representation $\rho_{A,p}$.

\begin{lemma}[A filtration of a lattice quotient]\label{lem:lattice}
Let $W$ be a finite-dimensional $\Q_p$-space with a full $\Z_p$-lattice $\Lambda$. Let $0=W_0\subset\cdots\subset W_s=W$ be a filtration. Put
\[
 D_i=W_i/W_{i-1},\qquad \Lambda_i=(W_i\cap\Lambda)/(W_{i-1}\cap\Lambda).
\]
Suppose $H\subset W/\Lambda$ is a finite subgroup. For each $i$ let $S_i$ be an operator on $W$ preserving $\Lambda$ and the filtration, annihilating $H$ modulo $\Lambda$, and invertible on $D_i$. Then
\[
 |H|\le\prod_{i=1}^s|\det_{\Q_p}(S_i\mid D_i)|_p^{-1}.
\]
\end{lemma}
\begin{proof}
Filter $H$ by its intersections with $(W_i+\Lambda)/\Lambda$. Projection to $D_i/\Lambda_i$ has kernel equal to the preceding step on the $i$th filtered piece. Since $S_i$ kills $H$, the $i$th quotient embeds into the kernel of $S_i$ on $D_i/\Lambda_i$. This kernel is $S_i^{-1}\Lambda_i/\Lambda_i$, of order $[\Lambda_i:S_i\Lambda_i]$. Multiply the indices.
\end{proof}
Each step may use a different operator. In particular, we need no splitting of $\Lambda$. We apply the lemma to $W=V_p A$, $\Lambda=T_p A$, using the canonical identification $V_p A/T_p A=A[p^\infty](\Qb)$.

\subsection{CM data and the reflex norm}
Let $B/L$ be geometrically simple of dimension $h\ge1$, with CM and all geometric endomorphisms defined over $L$. Its rational endomorphism algebra is a CM field $F$ of degree $2h$, and its CM type $\Phi$ is primitive \cite[Propositions~3.6(a), 3.13 and 7.9]{CM}. The reflex field $E$ lies in $L$ by \cite[Proposition~7.11]{CM}. If $\Omega$ is the normal closure of $F$, then $E\subset\Omega$ and $[\Omega:\Q]\le(2h)!$.

Write $J_M=\A_{M,f}^{\times}$ and $V_M=\widehat{\OO}_M^{\times}$ for the group of finite ideles and its unit subgroup. The reflex norm $R:J_E\to J_F$ maps $V_E$ into $V_F$. We use the following description of the underlying morphism of tori \cite[\S1, especially Example~1.28 and Lemma~1.29]{CM}. Set
\[
 \mathcal I=\Hom(F,\Omega),\qquad \mathcal J=\Hom(E,\Omega).
\]
An embedding $j\in\mathcal J$ determines a conjugate type $j\Phi$ by extending $j$ to $\Omega$. The choice of extension is immaterial by the definition of $E$. In split coordinates the formula is
\begin{equation}\label{eq:matrix}
 R(x)_i=\prod_{j\in\mathcal J}x_j^{M_{ij}},\qquad
 M_{ij}=\mathbf 1_{\{i\in j\Phi\}}\quad (i\in\mathcal I).
\end{equation}
The rows indexed by $i,\bar i$ are complementary. All row sums are equal by transitivity, hence equal to $[E:\Q]/2$.

By \cite[Proposition~7.3(a)]{CM}, $V_p B$ is free of rank one over $F\otimes\Q_p$ for every $p$. The Galois action commutes with this algebra. The adelic Galois image $U=\rho_B(G_L)$, where $\rho_B=\prod_p\rho_{B,p}$, therefore consists of scalars whose local components are units by compactness. We do not assume that $\OO_F$ acts on $T_pB$ at primes dividing the conductor of $\End(B)$, cf.\ \cite[Remark~7.6]{CM}.

\subsection{Two factors of the same index}
For a nonzero integral ideal $\aaA\subset\OO_F$ define
\[
 J(\aaA)=\#(R(V_E)\bmod\aaA),\qquad
 U(\aaA)=\#(U\bmod\aaA),\qquad D_F=|\disc(F)|.
\]
Both reductions take place in $(\OO_F/\aaA)^\times$. We use $J(\OO_F)=U(\OO_F)=1$.
Write $h_F$ for the ideal class number of $F$.
\begin{proposition}\label{prop:index}
For $h\ge2$ there is $\delta_h>0$, depending only on $h$, such that for all $B/L$ as above and all $\aaA$,
\begin{equation}\label{eq:index}
 [L:\Q]\gg_h D_F^{\delta_h}\frac{J(\aaA)}{U(\aaA)} .
\end{equation}
For $h=1$ set $\delta_1=0$. Then \eqref{eq:index} holds with the stronger factor $h_F$ in place of $D_F^{\delta_1}$.
\end{proposition}
\begin{proof}
We use $\art_E(s)=\mathrm{rec}_E(s)^{-1}$ as in \cite[p.~76]{CM}. Since $E$ is totally imaginary, $\art_E:J_E\to G_E^{\ab}$ is onto. Write $q_E:G_E\to G_E^{\ab}$ for the quotient and put $Y=\art_E^{-1}(q_E(G_L))$. Passage to a quotient cannot increase the index, so
\begin{equation}\label{eq:twoindices}
 [L:E]\ \ge\ [J_E:Y]=[J_E:YV_E]\,[V_E:Y\cap V_E].
\end{equation}
For $s\in Y$, choose $\sigma\in G_L$ inducing $\art_E(s)$. By the main theorem of complex multiplication \cite[Theorem~9.10]{CM},
\begin{equation}\label{eq:rec}
 \rho_B(\sigma)=\alpha R(s),\qquad \alpha\in F^\times .
\end{equation}
Indeed, the quasi-isogeny in that theorem is from $B$ to $B^\sigma$ and is $F$-linear. Both $B$ and the action of $F$ are defined over $L$, so it is a rational self-isogeny in $F^\times$.

\smallskip
\noindent\emph{The unit factor.}
Fix a polarization of $B$ over $L$. Its Rosati involution on $F$ is complex conjugation by positivity \cite[Proposition~1.39]{CM}. The Weil pairing gives
\[
 \rho_B(\sigma)\overline{\rho_B(\sigma)}=\chi_{\rm cyc}(\sigma),
 \qquad R(s)\overline{R(s)}=\Nm_{E/\Q}(s).
\]
Indeed the first identity follows by moving a scalar across the pairing using Rosati and using nondegeneracy on the rational Tate module \cite[Ch.~I, \S\S13--14]{AV}. The second follows from the complementary rows of \eqref{eq:matrix}. For $z\in V_E$, Milne's reciprocity convention gives the exact equality
\begin{equation}\label{eq:cyc}
 \chi_{\rm cyc}(\art_E(z))=\Nm_{E/\Q}(z).
\end{equation}
Here $\chi_{\rm cyc}$ factors through $G_E^{\ab}$. By \cite[Lemma~9.5]{CM} the ratio is positive rational, and it is a unit at every finite place.

For $s\in Y\cap V_E$, equation~\eqref{eq:rec} gives $\alpha\in\OO_F^\times$ and the identities above give $\alpha\bar\alpha=1$. Thus $\alpha$ belongs to the group $\mu(F)$ of roots of unity, by Kronecker's theorem. It follows that $R(Y\cap V_E)\subset\mu(F)U$ and
\[
 [V_E:Y\cap V_E]\ \ge\ J(\aaA)/\bigl(|\mu(F)|\,U(\aaA)\bigr).
\]
Here $|\mu(F)|\ll_h1$ since $\varphi(|\mu(F)|)\le 2h$.

\smallskip
\noindent\emph{The orbit factor.}
By \eqref{eq:rec}, $R(YV_E)\subset F^\times V_F$. When $h=1$ the reflex norm identifies the two idele groups and their principal and unit subgroups. Hence
\[
 [J_E:YV_E]\ge [J_F:F^\times V_F]=h_F.
\]
We now prove the discriminant bound in all dimensions. Use the auxiliary torus
\[
 B_0(\C)=\C^\Phi/\Phi(\OO_F).
\]
It is an abelian variety with a model over $\Qb$ \cite[Example~3.4, Proposition~3.12 and Corollary~7.10]{CM}. It is isogenous over $\C$ to $B$, so its rational endomorphism algebra is $F$. The lattice is stable under $\OO_F$, whence $\End(B_0)=\OO_F$.
Choose a polarization $\lambda_0$ over $\Qb$ on $B_0$. It need not be principal.

We claim that $q_E^{-1}(\art_E(YV_E))$ fixes the \emph{polarized} isomorphism class of $(B_0,\lambda_0)$. Let $\tau$ belong to this subgroup and write $q_E(\tau)=\art_E(yz)$ with $y\in Y$, $z\in V_E$. Choose $\sigma\in G_L$ above $\art_E(y)$ and $\alpha$ as in \eqref{eq:rec} for $y$. Put
\[
 v=\alpha R(yz)=\rho_B(\sigma)R(z)\in V_F.
\]
By \eqref{eq:cyc}, $v\bar v=\chi_{\rm cyc}(\sigma)\Nm_{E/\Q}(z)=\chi_{\rm cyc}(\tau)$.
Apply \cite[Theorem~9.10]{CM} to $B_0$ to get a quasi-isogeny $\beta:B_0\to B_0^\tau$ with $\beta R(yz)=\tau$ on rational Tate modules. Then $f=\beta\alpha^{-1}$ satisfies $fv=\tau$.

As $\End(B_0)=\OO_F$, the element $v$ acts invertibly on every integral Tate lattice of $B_0$. Thus $f$ takes each lattice onto its conjugate. To see that $f$ is an actual isomorphism, clear denominators by $m\ge1$. For each $p\mid m$, the map $mf$ kills $B_0[p^{v_p(m)}]$ by the lattice inclusion. Hence it kills $B_0[m]$ and factors through $[m]$ in characteristic zero. The same argument applies to $f^{-1}$.

Finally, write $\psi$ and $\psi^\tau$ for the pairings associated with $\lambda_0$ and $\lambda_0^\tau$. On rational Tate modules
\[
 \psi^\tau(fvx,fvy)=\chi_{\rm cyc}(\tau)\psi(x,y)=\psi(vx,vy).
\]
The second equality uses Rosati on $B_0$ and $v\bar v=\chi_{\rm cyc}(\tau)$. Since $v$ is invertible this gives $f^\vee\lambda_0^\tau f=\lambda_0$ on Tate modules, hence on $B_0$. Indeed, a homomorphism acting as zero on $T_p$ kills all $p$-power torsion, which is dense in the complex torus. This proves the claim.

The subgroup in the claim has index $[J_E:YV_E]$ in $G_E$, since both maps are onto and $\ker\art_E\subset Y$. The type is primitive and the order is maximal, so Tsimerman's theorem on the field of moduli of a polarized CM variety \cite[Theorem~1.2]{Ts} gives
\[
 D_F^{\delta_h}\ll_h |G_\Q\cdot[B_0,\lambda_0]|
 \le [E:\Q]\,[J_E:YV_E].
\]
Combining these inequalities with \eqref{eq:twoindices} proves both assertions.
\end{proof}

\subsection{An ideal controlling all lattices}
Define the integral ideal $I$ of $\OO_F$ by
\begin{equation}\label{eq:I}
 v_{\PP}(I)=\min_{u\in U}v_{\PP}(u_{\PP}-1).
\end{equation}
To see that $I$ is nonzero, put $b_0=[V_E:Y\cap V_E]$ and $w=|\mu(F)|$, with $Y$ as above. Diagonal units $z\in\widehat{\Z}^{\times}$ satisfy $R(z)=z^{[E:\Q]/2}$ by \eqref{eq:matrix}. Since $z^{b_0}\in Y\cap V_E$ and $R(Y\cap V_E)\subset\mu(F)U$, we have $z^a\in U$ for $a=b_0w[E:\Q]/2$. For $p>a+1$, choose $z_p$ with $z_p^a\not\equiv1\pmod p$, and for $p\le a+1$ take $z_p=1+p$. This produces one $u$ for which all the valuations in \eqref{eq:I} are finite and almost all vanish.

\begin{lemma}\label{lem:I}
With the preceding notation,
\begin{equation}\label{eq:torsNI}
 \#B(L)_{\tors}\le \Nm I,\qquad [L:\Q]\gg_h D_F^{\delta_h}J(I).
\end{equation}
\end{lemma}
\begin{proof}
At $p$ filter $V_p B\simeq\bigoplus_{\PP\mid p} F_{\PP}$ by successive partial sums. For the quotient $F_{\PP}$ take $u\in U$ attaining the indicated minimum, and use $S=u-1$ in Lemma~\ref{lem:lattice}. Multiplication by $u_{\PP}-1$ has inverse absolute determinant $(\Nm\PP)^{v_{\PP}(I)}$. Multiplying over all places proves the first assertion. The second is Proposition~\ref{prop:index} with $U(I)=1$.
\end{proof}

\section{Counting local units at ramified primes}\label{sec:local}
Keep the notation of Section~\ref{sec:degree} and assume $h\ge2$. The following proposition concerns the reflex norm alone. In particular, the ideal may have different exponents at conjugate primes.
\begin{proposition}\label{prop:units}
For every nonzero integral ideal $\aaA$ of $F$, writing $N=\Nm\aaA$, we have
\begin{equation}\label{eq:dual}
 J(\aaA)\gg_{h,\eps} N^{1/h-\eps},\qquad
 J(\aaA)\gg_{h,\eps} N^{3/(2h)-\eps}D_F^{-2h}
\end{equation}
for each $\eps>0$. The constants are uniform in the primitive CM type.
\end{proposition}

\subsection{The rows of the reflex norm}
Let $r=\rk_{\Q}M$ and let $M_S$ denote the submatrix on rows $S\subset\mathcal I$.
\begin{lemma}\label{lem:rank}
We have $r\ge3$, and $\rk_{\Q}M_S\ge r|S|/(2h)$ for all $S$.
\end{lemma}
\begin{proof}
Lift $\Phi$ to a subset $\widetilde\Phi$ of $\Gal(\Omega/\Q)$. If the rows represented by $a,b\in\Gal(\Omega/\Q)$ coincide, then
$\mathbf 1_{\widetilde\Phi}(\sigma^{-1}a)=\mathbf 1_{\widetilde\Phi}(\sigma^{-1}b)$ for every $\sigma$. Thus $a^{-1}b$ belongs to the right stabilizer of $\widetilde\Phi$, which is $\Gal(\Omega/F)$ by primitivity \cite[Corollary~1.10]{CM}. Hence the $2h$ rows are distinct. They have equal nonzero sum. If $r\le2$ they lie on an affine line, which meets the Boolean cube in at most two points, as seen by projecting to any nonconstant coordinate.

The Galois group permutes the rows transitively while permuting the columns. For a fixed basis of $r$ rows, every translate meets $S$ in an independent set. Its mean intersection size is $r|S|/(2h)$.
\end{proof}

\subsection{The integral differential}
Fix a prime $p$. In this section write
\[
 \mathcal A=\OO_E\otimes\Z_p,\quad
 \mathcal B=\OO_F\otimes\Z_p,\quad
 \mathfrak b=\aaA\mathcal B,\quad n=[E:\Q].
\]
Use a place of $\Omega$ over $p$ to evaluate all embeddings in the common Galois splitting field $P/\Q_p$ given by the completion of $\Omega$ there. The norm map on units extends to a polynomial map $R:\mathcal A\to\mathcal B$ of degree $n/2$, with differential $D$ at $1$ given in split coordinates by $M$. To see integrality, write the input in a $\Z_p$-basis and expand \eqref{eq:matrix}. Each coefficient is a tuple of integral elements of $P$ equivariant under $\Gal(P/\Q_p)$. Such tuples belong to $\mathcal B$, since on each field factor they represent an element integral at its prime. Thus this assertion holds also at ramified primes.

For a selection of whole local factors of $\mathcal B$, let $S$ be the corresponding embeddings, $\mathcal B_S$ the product of the selected factors, and $D_S$ the projection of $D$. Put $r_S=\rk_\Q M_S$ and
\[
 L_S=D_S(\mathcal A),\qquad Z_S=(L_S\otimes\Q_p)\cap\mathcal B_S .
\]
\begin{lemma}\label{lem:sat}
There is a positive integer $C_h$ depending only on $h$ such that
$[Z_S:L_S]\le p^{v_p(C_h)}$ for all $p$ and $S$.
\end{lemma}
\begin{proof}
Use the trace pairings on the two rational algebras. In split coordinates the trace adjoint $D_S^*$ has matrix $M_S^{\mathsf t}$. Hence it sends $\mathcal B_S$ into $\mathcal A$ by the same integral-tuple argument, even if the trace pairings are not unimodular. It follows that
\[
 D_SD_S^*(Z_S)\subseteq L_S\subseteq Z_S.
\]
On the rational span of $L_S$ the determinant of $D_SD_S^*$ is the product $c_S$ of the nonzero eigenvalues of $M_SM_S^{\mathsf t}$. Indeed, over $\mathbb R$ the latter matrix has image $\im M_S$ and is positive definite there. This is a rank and characteristic polynomial calculation over $\Q$, so it holds after extension to $P$. The product $c_S$ is a positive integer, up to sign a coefficient of the characteristic polynomial. The empty product is $1$. The index of the leftmost lattice in $Z_S$ is $p^{v_p(c_S)}$. Take for $C_h$ the product of the finitely many possible values of $c_S$, since $M$ is a zero-one matrix with $2h$ rows and at most $(2h)!$ columns.
\end{proof}

\subsection{Integer layers and partial prime powers}
For $i\in\mathcal I$ let $\PP_i$ be the prime over $p$ induced by $i$ and put
\[
 t_i=\frac{v_{\PP_i}(\aaA)}{e(\PP_i/p)},\qquad a_p=v_p(N)=\sum_i t_i .
\]
A prime of ramification index $e'$ and residue degree $f'$ occurs $e'f'$ times. For $k\ge0$ set
\[
 \mathcal B_k=\mathcal B/(p\mathcal B+(\mathfrak b:p^k)),\qquad
 S_k=\{i:t_i\ge k+1\},\qquad
 \rho_k=\rk_{\F_p}(\mathcal A/p\mathcal A\xrightarrow{D}\mathcal B_k),
\]
where $(\mathfrak b:p^k)=\{x\in\mathcal B:p^kx\in\mathfrak b\}$. Write
\[
 u_i=\min(1,\max(t_i-k,0)),\qquad
 \Delta_k=\dim_{\F_p}\mathcal B_k=\sum_i u_i.
\]
Indeed, at $\PP$ with local data $e',f'$ and $b=v_{\PP}(\aaA)$ the quotient retains $\min(e',\max(b-ke',0))$ powers of $\PP$, each of dimension $f'$. Its zero condition at $i$ is $v_p(x_i)\ge u_i$. In particular $\sum_k\Delta_k=a_p$.

\begin{lemma}\label{lem:partial}
For $p>\max(n,2)$ with $p\nmid C_h$ we have
\[
 \rho_k\ge\max\{\Delta_k/h,\,r_{S_k}\}.
\]
\end{lemma}
\begin{proof}
The factors in $S_k$ survive in full modulo $p$. Lemma~\ref{lem:sat} shows that the projected image there is saturated, hence has rank $r_{S_k}$ modulo $p$. For the first bound we may suppose $\Delta_k>0$. As $D(1)=(n/2)1$, the image contains the constant line. This suffices if $\Delta_k\le h$.

Suppose $\Delta_k>h$. More than $h$ rows have $u_i>0$, so two of them are conjugate. Also some $i$ has $u_i>1/2$. For $x\in\mathcal A$ the vector
\[
 Y(x)=2D(x)-\Tr(x)\,1
 =D\left(2x-\frac{2}{n}\Tr(x)\,1\right)
\]
belongs to $D(\mathcal A)$ since $p>n$. Here $\Tr$ is the algebra trace to $\Z_p$. Its conjugate coordinates are opposite by \eqref{eq:matrix}. If it reduces to a constant in $\mathcal B_k$, that constant is zero. Indeed, reduction at the surviving conjugate pair gives $c=-c$ in the residue field and $p$ is odd.

It remains to find a nonzero reduction. At the chosen $i$ write
\[
 \ell(x)=Y(x)_i=\sum_{j\in\mathcal J}(2M_{ij}-1)j(x).
\]
Let $b_a$ be an integral basis of $\mathcal A$ over $\Z_p$ and $b_a^*$ its trace-dual basis. We have $p b_a^*\in\mathcal A$ for every $a$. In fact, if a trace-dual element $z$ had $v_p(z_v)\le-1$ on some factor $E_v$, pairing with the integral element supported there with value $1/(pz_v)$ would give $[E_v:\Q_p]/p\notin\Z_p$. Here $p>n$.

After splitting the algebra, the trace pairing is the dot product. Thus $\sum_a j(b_a)j'(b_a^*)$ is $1$ for $j=j'$ and $0$ otherwise. Consequently
\[
 \sum_a\ell(b_a)\ell(p b_a^*)=p\sum_j(2M_{ij}-1)^2=pn.
\]
The right side has valuation one. If every $Y(x)$ vanished in $\mathcal B_k$, both factors in every summand would have valuation at least $u_i>1/2$, a contradiction. We have found a second independent vector. Since $\Delta_k\le2h$, this proves the lemma.
\end{proof}

\subsection{Passing from ranks to numbers of units}
Let $J_p$ be the size of the image of $\mathcal A^\times$ in $(\mathcal B/\mathfrak b)^\times$ under $R$. We have $J(\aaA)=\prod_p J_p$ since the reflex norm acts prime by prime. The following argument counts the first layer without a smoothness assumption on the reduction.
\begin{lemma}\label{lem:graded}
For $p$ sufficiently large in terms of $h$ and $a_p>0$,
\[
 J_p\gg_h p^{\sum_{k\ge0}\rho_k}.
\]
\end{lemma}
\begin{proof}
Let $C_0=(\mathcal B/\mathfrak b)^\times$ and let $C_k$ be the image of $1+p^k\mathcal B$ for $k\ge1$. Then $C_0/C_1\simeq\mathcal B_0^\times$ since the ideal generated by $p$ in $\mathcal B/\mathfrak b$ is nilpotent and units lift modulo it. For $k\ge1$ the map $y\mapsto 1+p^ky$ identifies the additive group of $\mathcal B_k$ with $C_k/C_{k+1}$, by reducing modulo $\mathfrak b+p^{k+1}\mathcal B$. On this layer
\[
 R(1+p^kx)\equiv 1+p^kD(x)\pmod {p^{k+1}\mathcal B}.
\]
Thus the image contributes at least $p^{\rho_k}$ at depth $k$. More precisely, these are lower bounds for the indices $[H\cap C_k:H\cap C_{k+1}]$, where $H$ denotes the image of the units.

At depth zero choose $\rho_0$ output coordinates in $\mathcal B_0$ whose differentials at $1$ are independent. Denote the resulting polynomials on $\mathcal A/p\mathcal A$ by $f_1,\ldots,f_{\rho_0}$. They are algebraically independent over $\F_p$. Indeed, translate the input $1$ and its image to zero. In a nonzero polynomial relation the lowest nonzero homogeneous part evaluated on the independent linear terms would have to vanish, which is impossible.

Put $m=\lfloor p/(2n)\rfloor$. If a polynomial $Q$ of degree at most $m$ vanishes on the projected image of the units, then
\[
 \det(\text{multiplication by }x)\,Q(f_1(x),\dots,f_{\rho_0}(x))
\]
vanishes at every point of $\F_p^n$. The determinant vanishes on nonunits, and every unit of $\mathcal A/p\mathcal A$ lifts to a unit. The displayed polynomial has degree at most $n+mn/2<p$ for $p>2n$, so it is zero by successive univariate interpolation. The determinant equals one at $1$, hence algebraic independence forces $Q=0$. Evaluation on the projected image is therefore injective on the space of such polynomials. Its dimension $\binom{m+\rho_0}{\rho_0}\gg_h p^{\rho_0}$ bounds the number of image points from below. Multiplying all the indices proves the assertion.
\end{proof}

\subsection{Small primes and the global estimate}
For each of the finitely many remaining primes, including $2$, we show that
\begin{equation}\label{eq:small}
 \log_p J_p\ge \sum_{k\ge0}r_{S_k}-O_h(1).
\end{equation}
On $1+p^2\mathcal A$ the logarithm identifies $R$ with $D$ on $p^2\mathcal A$. Indeed the series for $\log(1+z)$ and $\exp(z)-1$ preserve valuations for $v_p(z)\ge2$, since $v_p(m!)\le(m-1)/(p-1)$. They are inverse there, and taking logarithms of \eqref{eq:matrix} gives the assertion.

Order the factors $B_1,\ldots,B_s$ of $\mathcal B$ by decreasing integer weights $w_j=\lfloor v_{\PP_j}(\aaA)/e(\PP_j/p)\rfloor$, using one prime per factor here. Two outputs from $1+p^2\mathcal A$ congruent modulo $\mathfrak b$ have logarithms congruent modulo $p^{w_j}B_j$ in each factor, by applying the valuation assertion to their ratio. Thus we may count the reductions of $D(p^2\mathcal A)$ modulo these powers.

Let $L^{(j)}$ and $Z^{(j)}$ be the lattices of Lemma~\ref{lem:sat} for the first $j$ factors and let $r_j'$ be their rank, with $r_0'=0$ here. Set $H_j=L^{(j)}\cap B_j$, viewing $B_j$ as the last summand. The projection onto the first $j-1$ factors maps $L^{(j)}$ onto $L^{(j-1)}$, so $H_j$ has rank $r_j'-r_{j-1}'$. Its saturation $Z^{(j)}\cap B_j$ contains it with index at most $p^{v_p(C_h)}$ by injection of the quotient into $Z^{(j)}/L^{(j)}$.

On the reduced images of $p^2 L^{(j)}$ the kernel of the same projection contains $p^2H_j$ reduced modulo $p^{w_j}B_j$. A saturated lattice is a direct summand over $\Z_p$. Hence this kernel has size at least
\[
 p^{w_j(r_j'-r_{j-1}')-2(r_j'-r_{j-1}')-v_p(C_h)} .
\]
Multiplication gives \eqref{eq:small}, since $s\le2h$ and
$\sum_j w_j(r_j'-r_{j-1}')=\sum_{k\ge0}r_{S_k}$ by counting the prefixes with $w_j>k$.

\begin{proof}[Proof of Proposition~\ref{prop:units}]
Lemma~\ref{lem:rank} gives at every prime
\[
 \sum_k r_{S_k}\ge\frac r{2h}\sum_i\lfloor t_i\rfloor
 \ge\frac{3}{2h}a_p-2h\,\mathbf 1_{\{p\mid D_F\}}.
\]
Indeed the $t_i$ are integral away from ramification, and the sum of their fractional parts is less than $2h$. At large primes Lemmas~\ref{lem:partial} and~\ref{lem:graded} give both this bound on the exponent of $p$ and the bound $\sum_k\Delta_k/h=a_p/h$, up to a fixed multiplicative constant. At small primes \eqref{eq:small} gives $J_p\gg_h p^{3a_p/(2h)}$ because $p$ is bounded. Multiply over $p\mid N$. A fixed factor $0<c_h\le1$ per prime costs at most $O_{h,\eps}(N^\eps)$ in the denominator, since $c_h\ge p^{-\eps}$ for sufficiently large $p$. Finally $\prod_{p\mid D_F}p^{2h}\le D_F^{2h}$.
\end{proof}

\Needspace{8\baselineskip}
\section{Geometrically simple factors}\label{sec:simple}
\begin{proposition}\label{prop:geo}
For $h\ge2$ there is a $\beta_h<h$ such that, whenever $B/L$ satisfies the hypotheses of Section~\ref{sec:degree}, we have
\[
 \#B(L)_{\tors}\ll_h [L:\Q]^{\beta_h}.
\]
\end{proposition}
\begin{proof}
Set $N=\Nm I$ for the ideal in \eqref{eq:I}. The first estimate in \eqref{eq:dual} has no discriminant loss. Use the second estimate with a small weight to gain a power of $N$. More precisely, put
\[
 \theta=\min\{1/2,\delta_h/(4h)\},\qquad \eps=\theta/(4h).
\]
Taking the geometric mean with weights $1-\theta,\theta$ in \eqref{eq:dual} and using \eqref{eq:torsNI}, we obtain
\[
 [L:\Q]\gg_h D_F^{\delta_h-2h\theta}
 N^{(1-\theta)/h+3\theta/(2h)-\eps}
 \ge N^{(1+\theta/4)/h}.
\]
Indeed $\delta_h-2h\theta\ge\delta_h/2$ and the exponent of $N$ is $(1+\theta/4)/h$. The upper bound $\#B(L)_{\tors}\le N$ gives $\beta_h=h/(1+\theta/4)$.
\end{proof}

\subsection{A filtration over the endomorphism field}
Let $A/K$ be any CM abelian variety of dimension $h$. Let $L$ be the fixed field of the kernel of the action on $\End_{\Kb}(A)$. Then $L/K$ is Galois of degree $b\ll_h1$. In fact $L\subset K(A[3])$ by Silverberg \cite[Theorem~2.4]{SilDef}, whence $b\le|\GL_{2h}(\F_3)|$. See also \cite[Theorem~1.1]{GK} for the bound on the endomorphism field.

By complete reducibility \cite[Ch.~I, Proposition~10.1]{AV} and the CM criterion \cite[Remark~3.5 and Proposition~3.6]{CM},
\[
 D=\End^0_{\Kb}(A)\simeq\prod_{i=1}^t M_{m_i}(F_i)
\]
where $F_i$ is the CM field of a geometrically simple factor $B_i$ of dimension $[F_i:\Q]/2$. The factors $B_i$ are taken up to geometric isogeny, with multiplicities $m_i$.

List all diagonal matrix units of the blocks as $f_1,\ldots,f_s$. Each is defined over $L$. Clear denominators and let $C_j$ be the image of a nonzero integral multiple of $f_j$. The sum map $\prod C_j\to A_L$ is an isogeny. Indeed the mutually orthogonal projectors sum to the identity, so they give its inverse in the rational isogeny category. The images of the first $j$ factors give a filtration over $L$ with quotients $Q_j$ that are $L$-isogenous to $C_j$.

For clarity, inclusion and rational projection identify $\End^0_{\Kb}(C_j)$ with $f_j D f_j$ equivariantly for $G_L$. This corner is a field, so $C_j$ is geometrically simple by complete reducibility. Conjugating by the $L$-isogeny $C_j\to Q_j$ gives the same assertions for $Q_j$. In particular $G_L$ fixes all integral endomorphisms of $Q_j$, since they inject into its rational endomorphism algebra. They therefore descend to $L$. We may apply Proposition~\ref{prop:geo} to each $Q_j$ of dimension at least two and use
\begin{equation}\label{eq:filterL}
 \#A(K)_{\tors}\le\#A(L)_{\tors}\le\prod_{j=1}^s\#Q_j(L)_{\tors}
\end{equation}
by \eqref{eq:fil}. No degree of an isogeny enters this inequality.

If all geometric factors are elliptic with one CM field $F$, their complex period lattices can be scaled into $F$ and are then commensurable. Thus there is a single block $D=M_h(F)$. The off-diagonal matrix units give $L$-isogenies between the images of the diagonal units. For one such elliptic image $B/L$, we obtain $A_L\sim_L B^h$ and
\begin{equation}\label{eq:rational}
 V_p A\simeq V_p(B)^{\oplus h}\simeq(F\otimes\Q_p)^h
\end{equation}
with $G_L$ acting by the same scalar on all summands. Using the same matrix units to identify the summands makes the $M_h(F)$-action the standard one. This identification is on rational representations. The integral Tate lattice of $A$ is kept throughout.

\Needspace{8\baselineskip}
\section{Descent for geometric powers of elliptic curves}\label{sec:descent}
When the geometric factors are isogenous elliptic curves, a nontrivial Galois action on the endomorphism algebra forces a power saving.

\begin{proposition}\label{prop:desc}
Let $A/K$ have dimension $h\ge2$ and be geometrically isogenous to a power of a CM elliptic curve. Write $D=\End^0_{\Kb}(A)\simeq M_h(F)$, with $F$ imaginary quadratic, and $d=[K:\Q]$.
\begin{enumerate}
\item If $G_K$ acts trivially on $D$, then $A\sim_K E^h$ for a CM elliptic curve $E/K$.
\item If the action on $D$ is nontrivial but fixes $F$ pointwise, then
$\#A(K)_{\tors}\ll_{h,\eps} d^{h-1+\eps}$ for every $\eps>0$.
\item If the action on $F$ is nontrivial, then
$\#A(K)_{\tors}\ll_{h,\eps}d^{2h/3+\eps}$ for every $\eps>0$.
\end{enumerate}
\end{proposition}

Let $L$ be the endomorphism field and $b=[L:K]\ll_h1$. The matrix-unit construction of Section~\ref{sec:simple} applies to the single block $M_h(F)$ regardless of $K$-simplicity. In particular, $A_L\sim_L B^h$ with $B/L$ elliptic and \eqref{eq:rational} holds. If the action is trivial, $L=K$ and this proves (i).

For the other two cases let $U,I$ be the scalar image and ideal attached to $B/L$ in Section~\ref{sec:degree}. For an imaginary quadratic CM field the reflex norm is an isomorphism. Proposition~\ref{prop:index} and $[L:K]\ll_h1$ give
\begin{equation}\label{eq:ell}
 d\gg_h h_F\frac{\varphi_F(\aaA)}{U(\aaA)},\qquad
 \varphi_F(\aaA)=\#(\OO_F/\aaA)^\times .
\end{equation}
We will also use Siegel's class number theorem \cite{Siegel}, in the form recorded in \cite[\S6.2]{CP},
\begin{equation}\label{eq:siegel}
 h_F\gg_\rho D_F^{1/2-\rho}\qquad(0<\rho<1/2).
\end{equation}
This bound is ineffective. The Euler product gives, for every $\eps>0$,
\[
 \varphi_F(\aaA)\ge \Nm\aaA\prod_{p\mid\Nm\aaA}(1-1/p)^2
 \gg_\eps(\Nm\aaA)^{1-\eps}.
\]
There are at most two factors over each rational prime, and $(1-1/p)^2\ge p^{-\eps}$ for sufficiently large $p$. In particular
\begin{equation}\label{eq:ideg}
 \Nm I\ll_{h,\eps}d^{1+\eps},
\end{equation}
by taking $\aaA=I$ and using $\eps/(1+\eps)$ as the loss in the Euler product.

Write $H=A(K)_{\tors}$. For $\sigma\in G_K$ let $T=\rho_{A,p}(\sigma)$ on $V_p A$. Its eigenvalues are $p$-adic units, since $T$ is a lattice automorphism. For a threshold $c_p\ge0$ we will take the sum of generalized eigenspaces satisfying
\begin{equation}\label{eq:near}
 v_p(\lambda-1)>c_p.
\end{equation}
On the quotient by this subspace the valuation of $\det(T-1)$ is at most $c_p$ times the dimension over $\Q_p$. The strict inequality is important at $2$. The selected sum descends to the local base field of the operator because the condition is invariant under its absolute Galois group.

\subsection{The center is fixed pointwise}
In case (ii), fix $\sigma\in G_K$ acting nontrivially on $D$ and trivially on $F$. On every $F_{\PP}^h$ in \eqref{eq:rational} the operator $T$ is $F_{\PP}$-linear and nonscalar. Indeed, conjugation by $T$ induces the given nonidentity $F$-automorphism of the matrix algebra after extension to $F_{\PP}$. Faithful scalar extension preserves the nonidentity of that automorphism.

Since $\sigma^b\in G_L$, $T^b$ acts by a nonzero scalar on each component. There $T$ is semisimple, and ratios of eigenvalues within the same component are $b$th roots of unity. Set $c_p=1$ if $p\mid b$ and $c_p=0$ otherwise. Every nontrivial $b$th root of unity $\xi$ satisfies $v_p(\xi-1)\le c_p$. Indeed, a root reducing to $1$ has $p$-power order $p^j$, and then $v_p(\xi-1)=1/\varphi(p^j)$ by evaluating the cyclotomic polynomial at $1$. Thus in each $F_{\PP}$-component at most one distinct eigenvalue satisfies \eqref{eq:near}. Since $T$ is nonscalar and semisimple, the associated subspace $W'_{\PP}$ has $F_{\PP}$-dimension at most $h-1$.

Filter by successive $F_{\PP}$-components, inserting $W'_{\PP}$ before the full component each time. The operators $T$ and all $u\in U$ preserve this filtration. On $W'_{\PP}$ apply Lemma~\ref{lem:lattice} with $u-1$ realizing $v_{\PP}(I)$. Its contribution is at most $(\Nm\PP)^{(h-1)v_{\PP}(I)}$. On each remaining quotient use $T-1$. The total $\Q_p$-dimension at $p$ is $2h$. Since $h\ge2$, we conclude from \eqref{eq:ideg}, with the loss rescaled, that
\begin{equation}\label{eq:fixed}
 |H|\le \left(\prod_{p\mid b}p^{2h}\right)(\Nm I)^{h-1}
       \ll_{h,\eps} d^{h-1+\eps}.
\end{equation}

\subsection{Complex conjugation on the center}
In case (iii), choose $\sigma\in G_K$ inducing conjugation on $F$ and put $m=\exp H$. Multiplication by a nonzero trace-zero element of $F$ is invertible and anticommutes with $T$. Thus $T$ is similar to $-T$ over $\Q_p$, and eigenvalues occur in pairs $\lambda,-\lambda$ with equal multiplicities. Take $c_p=v_p(2)$. Both members cannot satisfy \eqref{eq:near}, since the difference $2\lambda$ has valuation $c_p$. The selected subspace has dimension at most $h$ over $\Q_p$. Use multiplication by $m$ on this subspace and $T-1$ on the quotient in Lemma~\ref{lem:lattice}. Their contributions are at most $p^{h v_p(m)}$ and $p^{2h v_p(2)}$, respectively. Hence
\begin{equation}\label{eq:m}
 |H|\le 2^{2h}m^h.
\end{equation}

It remains to save a power in the exponent $m$. For each $u\in U$ the operator $\bar u=T uT^{-1}$ at every prime also belongs to the adelic image of $G_L$, by normality. Both $u$ and $\bar u$ fix $H$ and preserve the original Tate lattices. The sum and the product of $u-1$ and $\bar u-1$ therefore annihilate $H$. These two operators are scalars in $\widehat\Z$. The scalar annihilator of $H$ is $m\widehat\Z$, so
\[
 \Tr_{F/\Q}(u-1)\equiv \Nm_{F/\Q}(u-1)\equiv0\pmod m .
\]
Here trace and norm act componentwise on the finite adeles. In an integral basis $1,\omega$ write $u-1=x+y\omega$ modulo $m\OO_F$. The identity
\[
 \Tr(x+y\omega)^2-4\Nm(x+y\omega)=\disc(F)y^2
\]
gives the two necessary conditions
\[
 2x+\Tr(\omega)y\equiv0\pmod m,\qquad D_Fy^2\equiv0\pmod m.
\]
No division by $2$ has been used. Set $q=\gcd(D_F,m)$. For $p^a\Vert m$, the second congruence forces $p^{\lceil(a-v_p(q))/2\rceil}\mid y$. Thus there are at most $\sqrt{mq}$ choices of $y$ modulo $m$ and at most $\gcd(2,m)$ choices of $x$ for each. It follows that $U(m\OO_F)\le2\sqrt{mq}$.

Use \eqref{eq:ell} with $\aaA=m\OO_F$. We have $\varphi_F(m\OO_F)\ge\varphi(m)^2\gg_\rho m^{2-\rho}$ for every $0<\rho<1/2$. By \eqref{eq:siegel} and $q\le D_F$,
\[
 d\gg_{h,\rho}m^{3/2-\rho}h_F q^{-1/2}
 \gg_\rho m^{3/2-\rho}q^{-\rho}\ge m^{3/2-2\rho}.
\]
Using \eqref{eq:m} and choosing $\rho$ small enough that $h/(3/2-2\rho)\le2h/3+\eps$ proves (iii). This completes the proof of Proposition~\ref{prop:desc}.\hfill$\square$

\Needspace{11\baselineskip}
\section{Two elliptic curves with distinct CM fields}\label{sec:quant}
For two fixed geometrically nonisogenous CM elliptic curves, the torsion growth exponent of their product is $4/3$ by Hindry and Ratazzi \cite[Theorem~1.6]{HR}. See also Ratazzi \cite[Corollary~1.13]{Rat}. Here we prove a bound whose implied constant is uniform in both curves and their CM fields. The class number in the next proof compensates for ramification in the simultaneous norm image.

\begin{proposition}\label{prop:pair}
Let $E_1,E_2$ be elliptic curves over a number field $K$ of degree $d$, with distinct imaginary quadratic CM fields $F_1,F_2$. Then for every $\eps>0$,
\[
 \#E_1(K)_{\tors}\,\#E_2(K)_{\tors}\ll_\eps d^{4/3+\eps}.
\]
No smaller exponent in place of $4/3$ works for all $\eps>0$.
\end{proposition}
\begin{proof}
Set $M=F_1F_2$ and $L=KM$. The field $M$ is biquadratic over $\Q$ and $[L:\Q]\le4d$. Identify $F_i$ with its image in $\Qb$ under the action on the tangent space of $E_i$. This action is faithful in characteristic zero and $G_K$-equivariant. Thus all geometric endomorphisms are defined over $L$, and for this identification the CM type is the identity embedding. Its reflex norm is the identity.

Apply Section~\ref{sec:degree} to $E_i/L$. Write $I_i$ for the ideals in \eqref{eq:I} and set $N_i=\Nm I_i$. Relabel the curves so that $N_1\ge N_2$. Lemma~\ref{lem:I} bounds the product of torsion orders by $N_1N_2$.

\smallskip
\noindent\emph{A common index.}
Let $J_{12}$ be the order of the image of
\[
 V_M\longrightarrow
 (\OO_{F_1}/I_1)^\times\times(\OO_{F_2}/I_2)^\times,\qquad
 s\longmapsto\bigl(\Nm_{M/F_1}s\bmod I_1,\ \Nm_{M/F_2}s\bmod I_2\bigr).
\]
Put $Y=\art_M^{-1}(\im(G_L\to G_M^{\ab}))$. Then
\[
 [L:M]\ge[J_M:Y]=[J_M:YV_M]\,[V_M:Y\cap V_M],
 \qquad [L:M]\le d.
\]
For any $s\in Y$ choose a single $\sigma\in G_L$ above $\art_M(s)$. Norm compatibility gives
\[
 \art_{F_i}(\Nm_{M/F_i}s)=\sigma|_{F_i^{\ab}}\qquad(i=1,2).
\]
Indeed, $M/F_i$ is abelian, so $F_i^{\ab}\subset M^{\ab}$. Apply the norm diagram in \cite[Ch.~V, proof of Proposition~5.2, p.~178]{CFT} to finite abelian extensions of $F_i$ containing $M$ and pass to the inverse limit. Inverting both Artin maps preserves the relation. By \eqref{eq:rec},
\[
 \rho_{E_i}(\sigma)=\alpha_i\Nm_{M/F_i}(s),\qquad \alpha_i\in F_i^\times .
\]
For $s\in Y\cap V_M$ we have $\alpha_i\in\mu(F_i)$ and the left side is $1$ modulo $I_i$. The image of $Y\cap V_M$ has at most $6^2$ elements. Thus $[V_M:Y\cap V_M]\ge J_{12}/36$.

For arbitrary $s\in Y$ the same identities place $\Nm_{M/F_2}(s)$ in $F_2^\times V_{F_2}$. This holds on $YV_M$ as well. The image of $J_M$ in $J_{F_2}/F_2^\times V_{F_2}=\mathrm{Cl}(F_2)$ has index at most two. Indeed, the reciprocity law \cite[Ch.~V, Theorem~5.3(b)]{CFT} gives index $[M:F_2]=2$ for the norm subgroup modulo principal ideles, before quotienting by units. The archimedean factors are complex and their norm maps are surjective. It follows that $[J_M:YV_M]\ge h_{F_2}/2$. Together,
\begin{equation}\label{eq:jointupper}
 72d\ge h_{F_2}J_{12}.
\end{equation}

\smallskip
\noindent\emph{Two elementary counts in a quadratic field.}
Let $F$ be imaginary quadratic, $I$ any nonzero integral ideal, $N=\Nm I$ and $D_F=|\disc F|$. In any subgroup of $(\OO_F/I)^\times$, squaring has kernel of order $O_\eps(N^\eps)$. Indeed, modulo an odd prime ideal power the only square roots of $1$ are $\pm1$. For $\PP\mid 2$ put $e_{\PP}=v_{\PP}(2)$. If $u^2\equiv1\bmod\PP^b$, then
\[
 \min\{v_{\PP}(u-1),v_{\PP}(u+1)\}\le e_{\PP}.
\]
Consequently $u\equiv\pm1\bmod\PP^{\max(0,b-e_{\PP})}$, giving at most $2(\Nm\PP)^{e_{\PP}}\le8$ residues. There are at most two primes over $2$. The remaining product is bounded by $4^{\nu(N)}\ll_\eps N^\eps$, where $\nu(N)$ counts distinct rational prime factors.

Next consider the homomorphism
\[
 V_F\longrightarrow(\OO_F/I)^\times,\qquad v\longmapsto v/\bar v\bmod I.
\]
Choose an integral basis $1,\omega$ and set $\lambda=\omega-\bar\omega$. Let $t$ be the additive order of $\lambda$ in $\OO_F/I$, taking $t=1$ for the zero class. Since $t\lambda\in I$ and $|\Nm_{F/\Q}\lambda|=D_F$, we have
\[
 N\le t^2D_F.
\]
For $v=x+y\omega$ with $x,y\in\widehat\Z$, the kernel condition is $v-\bar v=y\lambda\equiv0\bmod I$, equivalently $y\in t\widehat\Z$. Thus the kernel is the inverse image of the scalar units $(\Z/t\Z)^\times$ under the surjection $V_F\to(\OO_F/t\OO_F)^\times$. Indeed a scalar is a unit in this ring exactly when it is prime to every $p\mid t$. The index is
\begin{equation}\label{eq:anti}
 \frac{\varphi_F(t\OO_F)}{\varphi(t)}\ge\varphi(t),
\end{equation}
since $\varphi_F(t\OO_F)\ge\varphi(t)^2$ by the Euler factors. For $t=1$ the index is one. The quotient $v/\bar v$ is formed \emph{before} reduction, so no stability of $I$ under conjugation is needed. By \eqref{eq:siegel}, for $0<\rho<1/2$ we have
\begin{equation}\label{eq:compensate}
 h_F\varphi(t)\gg_\rho D_F^{1/2-\rho}t^{1-2\rho}\ge N^{1/2-\rho}.
\end{equation}

\smallskip
\noindent\emph{Projection and kernel.}
Embed the two groups $V_{F_i}$ into $V_M$. For $x\in V_{F_1}$ and $v\in V_{F_2}$ the simultaneous norms of $xv/\bar v$ are
\[
 \bigl(x^2,\ \Nm_{F_1/\Q}(x)(v/\bar v)^2\bigr).
\]
The nonidentity automorphism of $M/F_i$ induces conjugation on the other quadratic field. Thus the first projection contains the squares modulo $I_1$, and its kernel contains the pairs $(1,(v/\bar v)^2\bmod I_2)$. Use the square-kernel bound with loss $\rho$ in each factor, and the Euler product bound for $\varphi_{F_1}(I_1)$ with loss $\rho$. Multiplying the two cardinalities and applying \eqref{eq:anti}--\eqref{eq:compensate} to $F_2,I_2$ gives
\[
 d\gg h_{F_2}J_{12}
 \gg_\rho N_1^{1-2\rho}N_2^{1/2-2\rho}
 \ge (N_1N_2)^{3/4-2\rho}.
\]
The last inequality uses $N_1\ge N_2$. Choose $0<\rho<3/8$ so small that $(3/4-2\rho)^{-1}\le 4/3+\eps$. This proves the upper bound.

\smallskip
\noindent\emph{Sharpness.}
Over $M=\Q(i,\sqrt{-3})$ take the curves $y^2=x^3-x$ and $y^2=x^3+1$. The automorphisms $(x,y)\mapsto(-x,iy)$ and $(x,y)\mapsto(\zeta_3x,y)$ give the maximal orders of $\Q(i)$ and $\Q(\sqrt{-3})$, respectively. Here $\zeta_3$ is a primitive cube root of unity. Both orders act over $M$, and $13$ splits in both fields. For $n=13^k$ let $K_n$ be the compositum over $M$ of the two $n$-division fields. Each $13$-adic Tate lattice is free of rank one over $\Z_{13}\times\Z_{13}$, since the integral idempotents split it into two lattices of rank one. Thus on each $E_i[n]$ the image lies in a diagonal group of order $\varphi(n)^2$. The two determinants coincide by the Weil pairing \cite[Ch.~III, \S8]{AEC}. Consequently
\[
 [K_n:\Q]\le4\varphi(n)^3\le4n^3,\qquad
 \#E_1(K_n)_{\tors}\,\#E_2(K_n)_{\tors}\ge n^4.
\]
Indeed, three diagonal entries determine the fourth. By the same pairing $\mu_n\subset K_n$, so $d_n=[K_n:\Q]$ tends to infinity. The product is at least $n^4\ge(d_n/4)^{4/3}$, proving optimality.
\end{proof}

\Needspace{10\baselineskip}
\section{Proof of the uniform power saving}\label{sec:dichotomy}

\begin{proof}[Proof of Theorem~\ref{th:outside}]
Use the filtration of Section~\ref{sec:simple} over the endomorphism field $L$. Its degree $[L:\Q]$ is $O_g(d)$. Write
\[
 \xi_g=\min\left\{\frac12,\ \min_{2\le h\le g}(h-\beta_h)\right\}>0,
 \qquad \kappa_g=\xi_g/2.
\]
There are three cases.

\smallskip
\noindent\emph{A factor of dimension at least two.}
For each such quotient of dimension $h$ use Proposition~\ref{prop:geo}, and for each elliptic quotient use the bound $O_g(d\log\log d)$ for large $d$ from \cite[Theorem~1.1]{CP}. The dimensions add to $g$. Hence \eqref{eq:filterL} gives
$\#A(K)_{\tors}\ll_g d^{g-\xi_g}(\log\log d)^g$.

\smallskip
\noindent\emph{Elliptic factors with at least two CM fields.}
Apply Proposition~\ref{prop:pair} over $L$ with $\eps=1/6$ to two quotients with different fields. The product of their torsion orders is $O_g(d^{3/2})$. Bounding the other $g-2$ factors separately gives $O_g(d^{g-1/2}(\log\log d)^{g-2})$ for large $d$.

\smallskip
\noindent\emph{Elliptic factors with a single CM field.}
We have a geometric elliptic power. If $G_K$ fixes the endomorphism algebra pointwise then Proposition~\ref{prop:desc}(i) gives both exceptional conditions. Otherwise parts (ii) and (iii) with $\eps=1/6$ give $O_g(d^{g-1/2})$, since $2g/3+1/6\le g-1/2$ for $g\ge2$.

In the first two cases $(\log\log d)^g\ll_g d^{\xi_g/2}$ for large $d$. Bounded degrees are covered by the finiteness argument in Section~\ref{sec:intro}. This proves Theorem~\ref{th:outside}.
\end{proof}

\Needspace{10\baselineskip}
\section{The contribution of each geometric class}\label{sec:rigidity}
Theorem~\ref{th:outside} leaves a problem about integral lattices. We choose elliptic quotients whose conductors multiply to the lattice index. A construction with the same index then gives the matching lower bound.

\subsection{A filtration with prescribed product of conductors}
Suppose $X\sim_{\C} E^g$, with $E$ a CM elliptic curve of CM field $F$. Put $O=\OO_F$. An isogeny $E^g\to X$ identifies the rational period space of $X$ with $F^g$ after scaling the periods of $E$. In these coordinates $X=\C^g/\Lambda$ with $\Lambda$ a full $\Z$-lattice in $F^g$. Put $M=O\Lambda$ and $s=[M:\Lambda]$.

\begin{lemma}\label{lem:flag}
There is a filtration of $X$ by abelian subvarieties whose successive quotients are elliptic curves with CM by orders of conductors $f_1,\ldots,f_g$ in $F$ satisfying
\[
                    f_1\cdots f_g=s.
\]
If $X=A_\C$ for a variety $A/K$ satisfying \eqref{eq:exception}, the filtration is defined over $K$, as are all the endomorphisms of the successive quotients.
\end{lemma}
\begin{proof}
For a rational prime $p$ use subscripts $p$ for tensoring with $\Z_p$. The $O_p$-module $M_p$ is free of rank $g$, since each local factor of $O_p$ is a discrete valuation ring. We call a vector primitive in $M_p$ if its image modulo each maximal ideal of $O_p$ is nonzero. Such a vector extends to a basis, by completing it on each local factor.

For each $p\mid s$, we can find a primitive vector in $\Lambda_p$. Indeed $O_p\Lambda_p=M_p$, so for each prime of $F$ above $p$ the vectors reducing to zero there cut out a proper subspace of $\Lambda_p/p\Lambda_p$. There are at most two such subspaces, and two proper subspaces cannot cover a vector space, even over $\F_2$. By the Chinese remainder theorem choose a single nonzero $v\in\Lambda$ with all these prescribed residues. If $s=1$ take any nonzero $v\in\Lambda$.

Put $W=Fv$ and let $\pi:F^g\to F^g/W$ be the quotient map. Then
\begin{equation}\label{eq:primitive}
               M\cap W=O(\Lambda\cap W).
\end{equation}
At $p\mid s$, both sides localized at $p$ equal $O_pv$ by primitivity. At the remaining primes $\Lambda_p=M_p$, which gives the equality there as well. Intersections commute with this localization by exactness. In particular, taking indices in the two exact sequences of lattices for $\pi$ gives
\begin{equation}\label{eq:indexsplit}
 s=[O(\Lambda\cap W):\Lambda\cap W]\,[O\pi\Lambda:\pi\Lambda].
\end{equation}

For a rank-one lattice $J\subset F$ the index $[OJ:J]$ equals the conductor of its multiplier ring $\{a\in F:aJ\subset J\}$. To see this locally, choose a primitive element of $J_p$ in $O_pJ_p$ as above and divide by it. The resulting lattice lies between $\Z_p$ and $O_p$. Writing $O=\Z+\Z\omega$, it has the form $\Z_p+p^a\Z_p\omega$ for some $a\ge0$. This is a ring containing $1$, hence it is its own multiplier ring, and its index is $p^a$. Multiplying the local indices proves the assertion.

The line $\C v$ cuts out an elliptic curve of lattice $\Lambda\cap W$, since $\C v\cap F^g=W$. The quotient has period lattice $\pi\Lambda$. Here every $F$-linear map is extended complex linearly. These subtori are algebraic since they lie in an abelian variety. Applying \eqref{eq:indexsplit} inductively proves the product formula.

For descent, the isogeny with $E^g$ identifies the rational endomorphism algebra with $M_g(F)$. Every member of the resulting flag is the image of an $F$-linear projector after multiplication by a nonzero integer clearing its denominators. Complex endomorphisms of an abelian variety over $\Qb$ are defined over $\Qb$ by full faithfulness under base change \cite[Proposition~7.9]{CM}. By \eqref{eq:exception} these integral endomorphisms are defined over $K$, so their images descend. For two consecutive subspaces choose a vector in the larger one outside the smaller. The corresponding column in $F^g$ gives a rational homomorphism from $E$ into the larger member of the flag. It is defined over $K$ because the $K$-isogeny $E^g\to A$ identifies $M_g(F)$ with $\End^0_{\Kb}(A)$ with its trivial $G_K$-action. In particular $G_K$ fixes $\End^0_{\Kb}(E)$. After clearing denominators and passing to the quotient we obtain a nonzero $K$-isogeny of elliptic curves. Conjugation by this isogeny identifies the rational endomorphism algebras over $K$, so $G_K$ also fixes the integral endomorphisms of the quotient.
\end{proof}

\subsection{An upper estimate uniform in the lattice}
Suppose $A/K$ satisfies \eqref{eq:exception} and write $X=A_\C$. The field $K$ contains $F$, as one sees from the tangent action on the elliptic quotient in Lemma~\ref{lem:flag}. For fixed $F$, Clark and Pollack \cite[Theorem~1.3]{CP} give
\begin{equation}\label{eq:weighted}
 f\,\#E'(K)_{\tors}\le (C_F+o_F(1))X_d
\end{equation}
as $d\to\infty$, uniformly for all elliptic curves $E'/K$ with CM by the order of conductor $f$ in $F$. We may take the error nonnegative. Applying \eqref{eq:fil} along the flag gives
\begin{equation}\label{eq:envelope}
 \frac{\#A(K)_{\tors}}{X_d^g}
 \le \frac{(C_F+o_F(1))^g}{s(X)} .
\end{equation}
Uniformity in the conductors is crucial here because the lattice is allowed to vary.

\begin{proof}[Proof of the upper bounds in Theorem~\ref{th:main}]
The bound for $T_g$ was proved in Section~\ref{sec:intro}. For $g\ge2$, Theorem~\ref{th:outside} makes the normalized contribution from outside \eqref{eq:exception} tend uniformly to zero. This includes every $X$ not geometrically isogenous to an elliptic power. In the other cases apply \eqref{eq:envelope}. For $g=1$ the fixed-order upper bound when $F\subset K$ is \eqref{eq:weighted}, and when $F\not\subset K$ the normalized contribution tends to zero by \cite[Theorem~1.6]{CP}.
\end{proof}

\subsection{Realizing the constant for a prescribed lattice}
\begin{proof}[Proof of the lower bounds in Theorem~\ref{th:main}]
It remains to treat $X=\C^g/\Lambda$ as above. The direction in which we compare the lattices matters, since a quotient by a subgroup of order $s$ can cost a factor of $s$ in rational torsion. Define the largest $O$-submodule of $\Lambda$ by
\[
 U=\{v\in\Lambda:Ov\subseteq\Lambda\}.
\]
For $O=\Z+\Z\omega$, multiplication by $\omega$ gives a surjection $\Lambda\to M/\Lambda$ with kernel $U$, since $M=\Lambda+\omega\Lambda$. In particular
\begin{equation}\label{eq:inner}
                         [\Lambda:U]=[M:\Lambda]=s .
\end{equation}
We will make the full $n$-torsion rational on the variety of lattice $U$ for suitable $n$, then divide by $\Lambda/U$.

\smallskip
\noindent\emph{Full torsion in dimension one.}
For $x$ tending to infinity let $n=s\prod_{p\le x}p$. Once $x$ exceeds all prime divisors of $s$, the prime support of $n$ is exactly the set of primes at most $x$. By Bourdon and Clark \cite[Corollary~1.7]{BC}, as used in \cite[\S4.2]{CP}, there are a field $K\supset F$ and an elliptic curve $E/K$ with maximal CM order $O$ and $E[n]\subseteq E(K)$ such that
\begin{equation}\label{eq:full}
 d=[K:\Q]=\frac{2h_F}{w_F}\varphi_F(nO)
 =\frac{2h_F}{w_F}n^2\prod_{\PP\mid nO}\left(1-\frac1{\Nm\PP}\right).
\end{equation}
Here $w_F=|O^\times|$ and $\varphi_F(nO)=|(O/nO)^\times|$. Indeed $[F(j(E)):F]=h_F$, and the reduced Cartan group has order $\varphi_F(nO)/w_F$ for $n\ge3$.

The product in \eqref{eq:full} includes all primes of norm at most $x$. Its only extra factors come from inert $p$ with $\sqrt x<p\le x$, and their product tends to $1$ since $\sum_{p>\sqrt x}p^{-2}=o(1)$. The number field Mertens theorem \cite[Theorem~2]{Ro} and the analytic class number formula give
\[
 \frac{n^2}{d}\sim \frac{w_F}{2h_F}e^\gamma
 \bigl(\operatorname*{Res}_{z=1}\zeta_F(z)\bigr)\log x
 =C_F\log x .
\]
By the prime number theorem $\log n=\log s+\sum_{p\le x}\log p\sim x$. Hence $\log d\sim 2x$ and $\log\log d\sim\log x$, and therefore $n^2/X_d\to C_F$. The fixed multiplier $s$ ensures divisibility by $s$ without changing this limit.

\smallskip
\noindent\emph{The maximal-order lattice.}
Write $E(\C)=\C/J$ for a fractional $O$-ideal $J$. The elliptic curve in \eqref{eq:full} may vary with $x$. To realize $U$ for any such $J$, put $P=J^{-1}U$ inside $F^g$. This is a finitely generated torsion-free module over the Dedekind domain $O$, hence projective. Choose a decomposition $O^m\simeq P\oplus P'$ and let $e\in M_m(O)$ be the projection onto $P$. All endomorphisms of $E$ are defined over $K$ since $F\subset K$, as follows from the faithful tangent action. Hence $B=e(E^m)$ is defined over $K$. Its lattice is
\[
              eJ^m\simeq J\otimes_O P\simeq U .
\]
Indeed the idempotent splits the period lattice, and the displayed isomorphism extends to the complex spans. Thus $B(\C)\cong\C^g/U$ and $B[n]\subseteq E^m[n]$ is rational over $K$.

\smallskip
\noindent\emph{The prescribed quotient.}
By \eqref{eq:inner} the subgroup $\Lambda/U$ of this complex torus has order $s$. Under the chosen identification it corresponds to a subgroup $H\subseteq B[s]\subseteq B[n]$, so every point of $H$ is $K$-rational. Form $A=B/H$ over $K$. Then $A_\C\cong X$. The image of $B[n]$ in $A(K)$ has order $n^{2g}/s$, whence
\[
 \limsup_{d\to\infty}\frac{T_X(d)}{X_d^g}
 \ \ge\ \lim_{x\to\infty}\frac1s\left(\frac{n^2}{X_d}\right)^g
 =\frac{C_F^g}{s}.
\]
The class with lattice $\OO_{\Q(\sqrt{-3})}^g$ gives $C^g$ in the unrestricted problem.
\end{proof}

\subsection{Finiteness at a positive fraction of the upper order}
\begin{proof}[Proof of the first part of Theorem~\ref{th:rigid}]
Fix $g,c$ and take $d$ sufficiently large. Since $d^{g-\kappa_g}=o(X_d^g)$, Theorem~\ref{th:outside} gives \eqref{eq:exception}. In the flag of Lemma~\ref{lem:flag}, write $E_i$ for the successive quotients. Each satisfies
\[
 cX_d^g\le\prod_j\#E_j(K)_{\tors}\le
                  (B X_d)^{g-1}\#E_i(K)_{\tors}
\]
for an absolute $B$ by \cite[Theorem~1.1]{CP}. Since $F\subset K$, \cite[Theorem~1.2]{CP} with parameter $c/(2B^{g-1})$ bounds $D_F$ in terms of $g,c$. The finitely many remaining fields admit a common threshold in \eqref{eq:envelope}, which bounds $s(X)$ in terms of $g,c$.

For fixed $F$, the modules $M=O\Lambda$ have only finitely many isomorphism classes. Indeed, successively projecting a full lattice in $F^g$ to one coordinate expresses $M$ as a direct sum of fractional ideals. At every step the nonzero image ideal is projective, so the exact sequence splits. There are finitely many ideal classes, and an $O$-module isomorphism extends to an $F$-linear change of coordinates. For a fixed $M$ there are only finitely many sublattices of bounded index, since each of index $s$ contains $sM$. This proves finiteness of the possible $X$. Choosing one flag for each such $X$ also shows that the elliptic curve in \eqref{eq:exception} can be chosen with $j(E)$ in a finite set depending only on $g,c$.

For each class with $C_F^g/s(X)<c$, Theorem~\ref{th:main} excludes it for all sufficiently large $d$. Taking the maximum of these finitely many thresholds proves the first assertion.
\end{proof}

\subsection{When the isogeny is an isomorphism}
\begin{proof}[Proof of \eqref{eq:thresholds}]
Suppose \eqref{eq:exception} holds, $s(X)=1$, and $O$ is a principal ideal domain. Then $\Lambda$ is a free $O$-module of rank $g$. The projections attached to an $O$-basis and the matrix units between its summands are integral endomorphisms of $X$. By \cite[Proposition~7.9]{CM} and \eqref{eq:exception} they all descend to $K$. The projections split $A$ as a product over $K$, and the two opposite matrix units between any two summands restrict to mutually inverse isomorphisms. Thus $A\cong_K E^g$ with $\End_{\Kb}(E)=O$.

For either supremum in \eqref{eq:thresholds}, assume its normalized upper limit is positive and choose a sequence of maximizers along which the ratio tends to that limit. By the first part, \eqref{eq:exception} holds eventually and we may pass to a subsequence with $X$ fixed. If $s(X)\ge2$, Theorem~\ref{th:main} bounds the upper limit by $C^g/2$. If $s(X)=1$ and $D_F\ge7$, the bound is $C^g(3/7)^{g/2}<C^g/2$. The remaining possibilities are $D_F=3,4$. Both maximal orders are principal ideal domains and the resulting elliptic factors have $j=0,1728$, respectively. The first case is excluded in both problems. The second is excluded for $U_g$, and contributes at most $C^g(\sqrt3/2)^g$ for $V_g$.

For sharpness take $F=\Q(\sqrt{-3})$ and the lattice
\[
                  \Lambda=O^{g-1}\oplus(\Z+2O).
\]
It has $s(X)=2$. For any elliptic power in this geometric isogeny class, the lattice is isomorphic to $J^g$ for a rank-one lattice $J$ in $F$, so its index is $[OJ:J]^g$. Since $g\ge2$, this cannot equal $2$. Thus $X$ is not even geometrically isomorphic to an elliptic power. Its upper limit $C^g/2$ is attained in the sense of Theorem~\ref{th:main} and contributes to both suprema. The lattice $\Z[i]^g$ gives the other lower bound for $V_g$, since its CM field differs from $\Q(\sqrt{-3})$. This proves both equalities.
\end{proof}

\clearpage
\begingroup\renewcommand{\baselinestretch}{1}\small
\subsection*{Methodology}
OpenAI ChatGPT (GPT-6, Codex) developed and reviewed the proofs, searched the literature, checked citations and drafted the \LaTeX{} manuscript. The arguments and text are primarily AI-generated. No formal verification was performed.

\endgroup
\end{document}